\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[letterpaper,margin=1.03in]{geometry}
\usepackage{graphicx,xcolor,caption,flafter}
\definecolor{inkblue}{HTML}{243F50}
\DeclareCaptionFont{inkblue}{\color{inkblue}}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={What fixed exposures identify about stationary diffusions},pdfauthor={Mark Gladden - Astra 6.2 Ultra},pdfsubject={Inverse problems for fixed-time occupation measurements of stationary diffusions},pdfkeywords={Occupation measures, entropy production, time reversal, Feynman–Kac transforms, collective Fourier modes, small-cell confinement}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\mathbf 1}
\newcommand{\av}[1]{\langle #1\rangle_p}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\Rea}{\operatorname{Re}}
\title{What fixed exposures identify about stationary diffusions}
\author{Mark Gladden - Astra 6.2 Ultra\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a stationary diffusion on a circle with calibrated angular coordinates, the exact joint law of the two quadratures of its first occupation harmonic at one known rectangular exposure determines the diffusivity, the stationary density, and the drift up to time reversal. The leading decay of a localized cosine transform gives the diffusivity. The next comparison retains the stationary starting density, which a normalized periodic equation separates from the magnitude of the current. For finitely many identical interacting particles on a flat torus with constant scalar diffusivity, a different measurement determines the total entropy production rate: high-frequency collective exposure power along the coordinate axes, together with the full unordered static configuration law. With a known smooth uniformly elliptic diffusion matrix, full residence images at two distinct durations instead determine the configuration density and the local dissipation, without static snapshots. Rectangular confinement also calibrates an unknown diagonal matrix in known axes. A finite-bin lower bound and forward calculations illustrate what remains measurable away from the ideal limits.
\end{abstract}
\section{A camera without time ordering}
Consider a stationary particle on a circular track. Its image in a single exposure
records the fraction of the shutter interval spent in each arc. Reversing the
entire trajectory leaves that image unchanged. Even a camera with arbitrarily
many independent exposures cannot tell a constant clockwise drive from its
counterclockwise reversal in the uniform steady state. Can it distinguish their
speed from zero? More generally, if the particle diffuses faster on one side
of the track, can an apparatus retaining just the fundamental spatial harmonic
separate that variation from an unknown drift?

For a circular track the answer is quantitative. Regard each exposure as the
mean of the unit vectors pointing to the successive positions of the particle.
Means near a given point on the unit circle give extra weight to paths
remaining near that angle. The rarity of those paths on the leading scale
measures the local diffusivity. At the next scale, a particle is more likely
to make such an exposure if it \emph{started} near that angle. Keeping this
factor, rather than replacing a finite-time transform by a principal
eigenvalue, is essential. The fact that the steady flux on a circle is a
single constant then gives a unique inverse up to its sign.

A simple example shows why the sign ambiguity need not hide the speed.
For constant $a$ and $b$ the reference has $b=0$ and both stationary laws
are uniform. The transform ratio below tends to $\exp[-Tb^2/(4a)]$.
Its limit is strictly below one for either sign of a nonzero drive.
For nonuniform $p$, the extra starting-density factor cannot be ignored.

Throughout, an exposure is a \emph{linear} time integral over a
known rectangular shutter. A physical image of $N$ particles of equal,
calibrated brightness is represented in particle units by the measure
\[
 M_T=\frac1T\int_0^T\sum_{i=1}^N\delta_{X_{i,t}}\dd t,\qquad M_T(1)=N .
\]
The joint law of $\Rea M_T(e^{\ii x})$ and $\operatorname{Im}M_T(e^{\ii x})$
is one observation model. The second moment of $M_T(e^{\ii k x})$ at a family
of wave numbers is another. Knowing the exact law of $M_T$ as a measure is
stronger than either. None requires matching particles across frames.
These are laws or moments across exposures, not values inferred from one
realization. All results concern stationary initializations. Spatial coordinates have
period $\ell=2\pi$. Rates are those of the specified overdamped diffusion,
with all coordinates even under reversal. Interpreting them as bath heat
requires additional physical assumptions including local detailed balance.

Section~\ref{sec:ring} treats the inverse problem for one complex harmonic.
Section~\ref{sec:high} explains why the collective power at high wave number
measures a spatially averaged drift term for interacting particles, and why a
static correction is needed. Section~\ref{sec:cage} instead conditions on full
images with exactly one unit of mass in each of several small cells. This
yields a pointwise rate but requires mobility calibration and a second
duration or a known static law. Sections~\ref{sec:finite} and~\ref{sec:tests}
give a finite-bin certificate, forward tests and the limitations of these
readouts.

\paragraph{Relation to earlier inverse and forward problems.}
Donsker and Varadhan \cite[Theorem 3.1 and Lemmas 3.4--3.5]{dv} studied the
inverse problem for tilted principal eigenvalues on every smooth relatively compact domain in Euclidean space and for every
smooth potential. Their concentration argument already singles out the diffusion
tensor and a divergence-plus-quadratic drift invariant. We recover the
one-dimensional version of that invariant only in combination with an
unknown stationary prefactor, from one fixed-time marginal law. The
observable also equals, up to the duration, the endpoint displacement of
a unit-speed planar particle of heading $X$, without translational noise.
Basu et al.\ \cite{basu} study the long-time forward tails for homogeneous rotational
diffusion. Neither a new well asymptotic nor a time-ordered observable is
needed below.

Stationary activity and static inflow are separated by Di Terlizzi
\cite[eqs.\ (8)--(9) of v1]{dit}, using temporal derivatives of correlations.
Time-symmetric correlation measurements give dissipation bounds in
\cite{dechant}. Forward field descriptions of many-particle entropy
production appear in \cite{pg,bb}. Tracking-free inference from chronologically
ordered Brownian movies \cite{movie} uses different data. The collective
covariance integrated below is an intermediate scattering correlation.
Short-time transport in colloids is studied, for example, in \cite{banchio}.
A linear residence image is not an intensity speckle pattern, whose
statistics require an optical model \cite{speckle}.

\section{Inverse problem for one complex harmonic}\label{sec:ring}
Let $L=a(x)\partial_x^2+b(x)\partial_x$ on $\T=\R/\ell\mathbb Z$.
Here $a,b$ are real smooth periodic functions, $\min a>0$, and $p$ denotes
the positive stationary probability density relative to $\dd x$. Its current
$J=bp-(ap)'$ is constant. Given the law of $Z=M_T(e^{\ii x})$ at fixed $T>0$
and a known origin and handedness, form
\begin{equation}\label{eq:F}
 F_b(y,\lambda)=\E_p \exp\{-\lambda T[1-\Rea(e^{-\ii y}Z)]\},\qquad
 y\in\T,\quad\lambda>0 .
\end{equation}
Changing $y$ or $\lambda$ is postprocessing, not another camera setting.
Use $F_*$ for the same transform under the uniform stationary generator
$S_*=\partial_x(a\partial_x)$. It can be computed once $a$ has been determined.

\begin{theorem}[Ring identification]\label{th:ring}
From the law of $Z$ one recovers the functions $a$ and $h$ in the following order:
\begin{align}
 a(y)&=2\left(\lim_{\lambda\to\infty}
       \frac{-\log F_b(y,\lambda)}{T\sqrt{\lambda}}\right)^2,&
 h(y)&=\frac1\ell\lim_{\lambda\to\infty}\frac{F_b(y,\lambda)}{F_*(y,\lambda)} .
 \label{eq:read}
\end{align}
For these data there is exactly one pair $(f,C)$, with $f$ positive smooth
periodic, $\int f^2\dd x=1$ and $C\ge0$, satisfying
\begin{equation}\label{eq:inv}
 -\frac{(af')'}{f}+\frac{2}{T}\log f-\frac{C}{af^4}=\frac{\log h}{T}.
\end{equation}
Then $p=f^2$, $|J|=2\sqrt C$, and the possible drifts and the stationary
entropy production rate are
\[
 b_\pm=a'+a(\log p)'\pm\frac{2\sqrt C}{p},\qquad
 \sigma=4C\int_\T\frac{\dd x}{a(x)p(x)} .
\]
Both signs give the same law of $Z$. The two choices coincide at $C=0$.
\end{theorem}

\subsection{What a tilted exposure measures}
Put $w=b-a'$ and $U=w'/2+w^2/(4a)$. The required comparison is
\begin{equation}\label{eq:local}
 \lim_{\lambda\to\infty}F_b(y,\lambda)/F_*(y,\lambda)
       =\ell p(y)e^{-T U(y)}.
\end{equation}
The derivative in $U$ is that of $b-a'$, not of the It\^o drift alone.
A local change of measure gives the right side on paths confined around
$y$. Its use on a circle with a nonzero current requires a \emph{relative}
bound on the remaining paths.

\begin{lemma}[Relative localization]\label{lem:loc}
Fix $y,T$ and an arc $I_\delta=\{d(x,y)<\delta\}$, $0<\delta<\pi/2$.
Write $W=1-\cos(x-y)$ and $Q_\lambda=\exp(-\lambda\int_0^T W(X_s)\dd s)$.
For the stationary reference and for the stationary $b$ process,
\[
 \E[Q_\lambda\one_{\{\exists s\in[0,T]:\,X_s\notin I_\delta\}}]
       =o(F_*(y,\lambda)).
\]
Moreover $-\log F_*/(T\sqrt\lambda)\longrightarrow\sqrt{a(y)/2}$.
\end{lemma}
\begin{proof}
Feynman--Kac gives $F_*=\ell^{-1}\pair{1}{e^{-TH_\lambda}1}$ in
$L^2(\mathrm{d}x)$, where $H_\lambda=-\partial_x a\partial_x+\lambda W$.
Write $E_0,E_1$ for its two lowest eigenvalues and $\phi>0$ for its
$L^2$-normalized ground state. With $c=\sqrt{a(y)/2}$, the single
nondegenerate well gives $E_0/\sqrt\lambda\to c$ and $E_1/\sqrt\lambda\to3c$.
For clarity, cut the circle at the boundary of a fixed small arc about $y$
and bracket by the Neumann and Dirichlet direct sums. The exterior form
costs order $\lambda$ per unit norm. On the arc bound $a$ above and below
by $a(y)\pm\eta$ and $W$ by $(1\pm\eta)(x-y)^2/2$, with $\eta\downarrow0$
as the arc shrinks. Under $z=\lambda^{1/4}(x-y)$ these comparison forms,
divided by $\sqrt\lambda$, are harmonic oscillators on expanding intervals.
Their first two Neumann and Dirichlet eigenvalues converge to their line
values. Compactly supported trial functions give the upper bounds, while
bounded kinetic and quadratic moments give local compactness and tightness
for the corresponding lower bounds. The min--max principle followed by
$\eta\downarrow0$ gives the two limits. See also \cite{simon} for the
general nondegenerate-well expansion.

The ground energy bound yields $\norm{\phi'}_2=O(\lambda^{1/4})$.
The one-dimensional Sobolev inequality gives
$\norm{\phi}_\infty=O(\lambda^{1/8})$. Positivity implies
$\int\phi\dd x\ge1/\norm{\phi}_\infty$, so
\[
 c_1\lambda^{-1/4}e^{-TE_0}\le F_*\le e^{-TE_0}.
\]
This proves the leading rate. On the complement of $I_{\delta/4}$,
$\lambda W-E_0\ge c_\delta\lambda$ for large $\lambda$. The sum of
exponentials decaying from the two endpoints of this exterior interval
at rate $\alpha\sqrt{\lambda}$ is a supersolution of
$(H_\lambda-E_0)u=0$ there for small fixed $\alpha>0$: the negative
second-derivative cost is at most $\norm a_\infty\alpha^2\lambda$ and the
coefficient-derivative term is $O(\sqrt\lambda)$. Match the endpoint bounds
by multiplying by $\norm{\phi}_\infty$ and use the maximum principle. In
particular $\norm{\one_{I_{\delta/2}^c}\phi}_2$ is bounded by a polynomial
times $e^{-\gamma_\delta\sqrt\lambda}$ for some $\gamma_\delta>0$.

At a specified time $s$ the weighted mass of $I_{\delta/2}^c$ equals
$\ell^{-1}\pair{e^{-sH_\lambda}1}{\one_{I_{\delta/2}^c}
e^{-(T-s)H_\lambda}1}$. Split the longer semigroup factor into its
ground projection and the orthogonal complement. For the first term use
the exterior bound, and for the second use $E_1-E_0\ge c'\sqrt\lambda$
for a time at least $T/2$. The shorter factor has norm at most
$\sqrt\ell e^{-E_0\min(s,T-s)}$. Thus uniformly in $s$ this mass is at most
a polynomial times $e^{-TE_0-\kappa_\delta\sqrt\lambda}$. A mesh including
the endpoints, of spacing at most $\lambda^{-1}$ and with $O(1+\lambda T)$
points, gives the same type of bound for any sampled visit. If the full arc
is exited without a sampled visit outside the half arc, some mesh interval
has a displacement of at least $\delta/2$ from its starting point. Lift the
short increment to the line. Bounded drift and quadratic variation at most
$2\norm a_\infty/\lambda$ on that interval bound its unweighted probability
by $O(e^{-c''_\delta\lambda})$ by the exponential martingale inequality.
A union bound and $Q_\lambda\le1$ prove the stronger exponential estimate
for the reference exit event $E$.

The stationary drifted path law has a density $D_T$ relative to the
reference, including the bounded initial factor $\ell p(X_0)$. Its positive
moments of every finite order exist by Girsanov's formula, since $w/\sqrt{2a}$
is bounded. For conjugate exponents $r,q>1$,
\[
  \E_b[Q_\lambda\one_E]\le \norm{D_T}_{L^r(*)}
   \big(\E_*[Q_{q\lambda}\one_E]\big)^{1/q}.
\]
Its exponential rate in $\sqrt\lambda$ is at most
$-(Tc+\kappa_\delta)/\sqrt q$ in the logarithm, after decreasing
$\kappa_\delta$ if necessary. Choose $q$ near one so this is less than
$-Tc$. It then vanishes relative to $F_*$. This excludes in particular
trajectories winding around the circle.
\end{proof}

On $I_\delta$ choose a primitive $\chi'=w/(2a)$. On paths staying inside,
the stochastic exponential for the drift change, expressed by It\^o's
formula, is
\[
 \ell p(X_0)\exp\left\{\chi(X_T)-\chi(X_0)
      -\int_0^T\big[(a\chi')'+a(\chi')^2\big](X_s)\dd s\right\}.
\]
This follows also by stopping at exit and extending $\chi$ smoothly off a
slightly larger arc. The integrand equals $U$.
The ratio of this expression to $\ell p(y)e^{-T U(y)}$ is between
$e^{-\omega(\delta)}$ and $e^{\omega(\delta)}$ with
$\omega(\delta)\to0$, by compactness and positivity of $p$. Use
Lemma~\ref{lem:loc}, take $\lambda\to\infty$ and then $\delta\downarrow0$.
This proves \eqref{eq:local}, and the finite positive ratio transfers the
leading reference rate to the unknown system without using prior knowledge
of $a$ in the first limit of \eqref{eq:read}.

\subsection{Separating the stationary prefactor from the action}
\begin{proof}[Completion of the proof of Theorem~\ref{th:ring}]
Stationarity gives $w=2af'/f+J/f^2$ with $f=\sqrt p$. Substitution into
$U$ gives
\[
 \tfrac12 w'+\frac{w^2}{4a}
   =\frac{(af')'}{f}+\frac{J^2}{4a f^4}.
\]
The derivative of $J/(2f^2)$ cancels the term linear in $J$ from the
square. Thus $h=f^2e^{-TU}$ gives \eqref{eq:inv} with $C=J^2/4$,
establishing existence for data from the model.

For uniqueness let $f_2/f_1=g$ for two solutions. The difference of the
negative differential terms in \eqref{eq:inv} is
$-(af_1^2g')'/(f_1^2g)$, which is nonnegative at a maximum of $g$ and
nonpositive at a minimum. For fixed $x,C\ge0$, the function
$2\log f/T-C/(af^4)$ is strictly increasing in $f>0$. If $C_2=C_1$,
a maximum ratio greater than one would make the left-side difference
strictly positive. Reversing the roles gives $f_1=f_2$. If $C_2>C_1$,
at any minimum ratio $\le1$ the zeroth-order difference is strictly
negative while the differential difference is nonpositive. Hence $f_2>f_1$
everywhere, contrary to normalization. This proves the asserted uniqueness,
not existence for arbitrary noisy $h$.

For fixed $a,p$ the stationary reversed generator $p^{-1}L^\dagger(p\,\cdot)$
has flux $-J$ and the displayed opposite drift. Reversing a trajectory
preserves $Z$. The local squared current velocity in inverse-diffusivity
units is $J^2/(ap^2)$, whose $p$-integral gives the stated rate.
\end{proof}

\paragraph{Identical independent emitters and loss of phase.}
For $N$ known independent identical stationary rings, the transform of the
unnormalized sum is formed by replacing the constant $1$ in \eqref{eq:F}
by $N$. It equals $F_b^N$ by independence. Its positive $N$th root supplies
the single-ring transform. This argument does not apply to interactions.
A single cosine quadrature cannot distinguish $x$ from $-x$, though that
reflection generically changes $a(x)$ and is not stationary time reversal.
The modulus also discards the angular origin. If the phase origin or
handedness is uncalibrated, coefficients are identified only in the sensor's
coordinate, up to that external coordinate choice. If the duration is
unknown, time rescaling trades $L$ for $cL$ and $T$ for $T/c$ without
altering the normalized image law. A nonrectangular or moving shutter
implements a different transform. More explicitly, a fixed sensor
relabeling $x'=s x+\alpha$, $s=\pm1$, sends $(a,b)$ to
$(a(x),s b(x))$ at $x'$. It gives a rotated $Z$ or a rotated $\overline Z$,
not a change in the dynamics. An unobserved phase varying from image to
image need not preserve the two-quadrature law at all.

Figure~\ref{fig:ring} illustrates why exact identification from an exposure
law does not imply that its tail can be learned from a modest sample.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/ring.pdf}
\caption{One harmonic, two demands on the data.
(A) Maximum absolute density error across 48 target angles for the
2048-site forward reconstruction. (B) At $y=0.32$ on the 1024-site grid,
the ordinate is $\log_{10}[F_b(y,2\lambda)/F_b(y,\lambda)^2]$.
The ratio itself minus one is the number of independent exposures needed
for unit relative variance of the direct average. The panels use
different tilt ranges; symbols are individual model calculations,
not observations of a camera. See Section~\ref{sec:tests}.}
\label{fig:ring}
\end{figure}

\section{Collective Fourier power at a fixed shutter}\label{sec:high}
Take $N$ fixed on the flat $d$-torus, with smooth permutation-equivariant
drift $b$, scalar constant $D>0$ and independent isotropic noises of
covariance $2D\,\mathrm{Id}$ per unit time. The generator on the labelled
configuration torus is $L=D\Delta+b\cdot\nabla$. The unique stationary density
$p>0$ is smooth and exchangeable. The unordered instantaneous configuration
law determines this particular labelled lift uniquely, by uniformly
randomizing labels on each unordered configuration. Define
\[
 u=D\nabla\log p,\quad v=b-u,\quad I(p)=\int p|\nabla\log p|^2,\quad
 \sigma=\av{|v|^2}/D.
\]
For each laboratory coordinate vector $e$ and positive integer $k$, set
\[
 F^0_{k,e}=\sum_{i=1}^Ne^{\ii k e\cdot x_i},\quad
 Z_{k,e}=M_T(e^{\ii k e\cdot x}),\quad
 B_e(k)=\tfrac T2\E|Z_{k,e}-\E Z_{k,e}|^2 .
\]

\begin{theorem}[Collective power and static Fisher information]\label{th:high}
For each axis, at any fixed $T>0$,
\begin{align}
 B_e(k)&=\frac{N}{Dk^2}-\frac{H_e}{k^4}+O(k^{-6}),\label{eq:exp}\\
 H_e&=\frac{1}{D^3}\sum_i\av{v_{i,e}^2-u_{i,e}^2}+\frac{N}{TD^2}.
 \nonumber
\end{align}
Consequently $D=N/\lim k^2 B_e(k)$ if not calibrated, and
\begin{equation}\label{eq:sig}
 \sigma= D I(p)+\sum_e\left\{
   \lim_{k\to\infty} D^2k^4\left[\frac{N}{Dk^2}-B_e(k)\right]-\frac NT
        \right\}.
\end{equation}
Here the limits are along integer wave numbers with $N,T$ and the
coefficients fixed. Only the centered second moments are used, but they
are needed along an unbounded sequence on every axis. The error constant
in \eqref{eq:exp} is not uniform over systems.
\end{theorem}

\begin{proof}
In complex $L^2(p)$, with inner product conjugate-linear in the first
argument, center $F=F^0_{k,e}-\av{F^0_{k,e}}$. Stationarity on the two
triangles of $[0,T]^2$ gives the real part of the integrated lag covariance,
\[
 B_e(k)=\Rea\int_0^T(1-t/T)\pair F{e^{tL}F}_p\dd t .
\]
On the mean-zero space let $R=(-L)^{-1}$ and extend it by zero on constants.
These inverses are bounded: the real part of $\pair g{-Lg}_p$ equals
$D\int p|\nabla g|^2$, since $\dv(pv)=0$, and the weighted Poincar\'e
inequality gives exponential semigroup decay on mean-zero functions.
Two integrations yield
\begin{equation}\label{eq:R}
 B_e(k)=\Rea\pair F{\big[R-T^{-1}R^2(1-e^{TL})\big]F}_p .
\end{equation}

We give a direct expansion so that no self-adjointness of $R$ is needed.
For $E_i=e^{\ii k e\cdot x_i}$ the conjugated differential expression
on a smooth amplitude is $Dk^2-\ii k M_i-L$, where
$M_i=2D\partial_{i,e}+b_{i,e}$. For input $E_i q$, the coefficients of
an approximate solution $E_i\sum_{j\ge0}k^{-2-j}q_j$ satisfy
\[
 q_{-1}=0,\quad q_0=q/D,\qquad
 Dq_j=\ii M_i q_{j-1}+Lq_{j-2}\quad (j\ge1).
\]
Truncating after $q_m$ leaves an $L^2(p)$ residual $O(k^{-m-1})$.
The input and output means of each such oscillatory smooth amplitude
are smaller than every inverse power by integration by parts. Center the
approximate solution and apply the bounded inverse to its centered residual.
Since $m$ is arbitrary, this justifies termwise expansion to any fixed
order in $L^2(p)$. With $q=1$, the three leading terms are
\[
 R E_i=E_i\left[\frac{1}{Dk^2}+\frac{\ii b_{i,e}}{D^2k^3}
   -\frac{2D\partial_{i,e}b_{i,e}+b_{i,e}^2}{D^3k^4}
   +O_{L^2(p)}(k^{-5})\right].
\]
For real $q$ the recursion makes odd-indexed coefficients imaginary and even ones real.
Iterating the expansion (extending sufficiently far before applying the
bounded $R$) gives $R^2E_i=E_i/(D^2k^4)$ to leading order, with an
imaginary amplitude $2\ii b_{i,e}/D^3$ at order $k^{-5}$: one copy comes
from $R$ acting on the leading amplitude, the other from its leading action
on the next amplitude. Only the real diagonal contraction has an even-power
expansion. Positive-time heat evolution on
the compact elliptic torus has a smooth kernel, so $e^{TL}E_i$ is
superalgebraically small by integration by parts in its input coordinate.
For $j\ne i$, terms of $\pair{E_j}{RE_i}_p$ or $\pair{E_j}{R^2E_i}_p$
have oscillatory factor $e^{\ii k e\cdot(x_i-x_j)}$ against a smooth
amplitude and $p$. Integration by parts, with an arbitrarily long
expansion, makes the entire cross term superalgebraically small.
This argument uses no independence of the particles' positions.

The real diagonal contribution in \eqref{eq:R} therefore has error
$O(k^{-6})$ after the displayed $k^{-4}$ terms. Finally
\[
 \av{2D\partial_{i,e}b_{i,e}+b_{i,e}^2}
  =\av{b_{i,e}^2-2u_{i,e}b_{i,e}}
  =\av{v_{i,e}^2-u_{i,e}^2}
\]
by periodic integration by parts. Summing proves \eqref{eq:exp} and
then \eqref{eq:sig}.
\end{proof}

The shutter term $N/T$ in each direction is present even in free equilibrium.
For one particle with constant velocity component $b_e$ and uniform
stationary density, \eqref{eq:R} is exactly
\[
 B_e(k)=\Rea\left[\frac1z-\frac{1-e^{-Tz}}{Tz^2}\right],\qquad
 z=Dk^2-\ii k b_e .
\]
For one particle the mean full residence measure gives $p\,\dd x$
without static snapshots. For interacting particles that mean gives only
one-body information.

\paragraph{Two particles for which the Fisher correction matters.}
Let $r=x_1-x_2$ on two rings, $p\propto e^{\kappa\cos r}$, and
$v_1=v_2=c_0+c_1\cos r$. The drift $b=v+D\nabla\log p$ preserves $p$
because $(\partial_1+\partial_2)[p(c_0+c_1\cos r)]=0$. Each marginal is
uniform while $D I(p)=2D\kappa^2\av{\sin^2 r}$. With
$c_0=-c_1\av{\cos r}$ the one-body flux vanishes despite positive
$\sigma$ for $c_1\ne0$. With $c_1=0$ and
$c_0^2=D^2\kappa^2\av{\sin^2r}$ the $k^{-4}$ coefficient agrees with that
of free equilibrium despite positive dissipation for $\kappa\ne0$.
With $v=0$ the shutter-corrected term is negative for $\kappa\ne0$.
These are equalities of particular coefficients, not of complete image laws.
In principle the static correction can be obtained without explicit density
estimation by the variational identity
\[
 I(p)=\sup_h\av{2\dv h-|h|^2}.
\]
Indeed integration by parts completes the square with maximizing smooth
field $h=-\nabla\log p$, which is already permutation-equivariant. The
difficulty of learning this field in $Nd$ variables is a separate error source.

The sign of the finite-wave-number error depends on the drift and on
the wave number; Figure~\ref{fig:power} displays the four distinct
error curves of the two-ring example.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/power.pdf}
\caption{Signed errors of the collective-power rate estimate in
\eqref{eq:sig} for the two-ring model of Section~\ref{sec:tests}.
Each marker subtracts the true rate from the finite-$k$ estimate using
the configuration Fisher correction. The shear and its time reversal
agree at all 11 tested modes to the reported precision. The right panel
expands the vertical scale to resolve the remaining bias. Lines join
computed modes, not additional measurements.}
\label{fig:power}
\end{figure}

\paragraph{Sampling and calibration.}
For a pair of independent exposures $U=(T/4)|Z-Z'|^2$ has mean $B_e(k)$
and lies in $[0,TN^2]$. Hoeffding's inequality and a union bound for $M$
independent pairs give, simultaneously over the $d$ axes with probability
at least $1-\delta$, an error per axis in the scaled power at most
\[
 D^2k^4 TN^2\sqrt{\frac{\log(2d/\delta)}{2M}} .
\]
With known $D$ and Fisher term, choose $k\asymp M^{1/12}$ and use
\eqref{eq:exp}: the total error is $O(M^{-1/6})$ at fixed $d,\delta$,
with model-dependent bias constant. This is not a minimax rate.
With $A_k=k^2B_e(k)$, the combinations $[4A_{2k}-A_k]/3$ and
$(4/3)k^2[A_{2k}-A_k]$ estimate $N/D$ and $H_e$ with deterministic
errors $O(k^{-4})$ and $O(k^{-2})$, respectively. The finite-$k$
estimate need be neither nonnegative nor a lower bound.

\paragraph{A finite-band obstruction.}
Consider a stationary uniform two-dimensional torus with constant $D$ and
drift $(a_m\sin(my),0)$. Couple to equilibrium with identical initial
positions and Brownian motions. The additional horizontal displacement is
$S_t=a_m\int_0^t\sin(mY_s)\dd s$. Since the stationary sine covariance is
$e^{-Dm^2|s-s'|}/2$,
\[
 \E |S_t|^2=a_m^2\int_0^t(t-s)e^{-Dm^2s}\dd s
         \le \frac{a_m^2t}{Dm^2}.
\]
Any fixed finite family of residence integrals against bounded Lipschitz
test functions therefore converges in $L^1$ under this coupling to its
equilibrium counterpart for $a_m=\sqrt m$. Indeed, for a Lipschitz test
$g$ the expected absolute difference of the normalized integrals is at most
$T^{-1}\operatorname{Lip}(g)\int_0^T(\E |S_t|^2)^{1/2}\dd t$. Yet
$\sigma=a_m^2/(2D)\to\infty$. Thus even the Wasserstein-$1$ distance between the finite-dimensional
observation laws tends to zero while the rates diverge. This precludes
stability in that observation metric over the unrestricted smooth class.
It gives neither equality of laws at fixed $m$ nor a lower bound in total
variation.

\section{Local dissipation from many-particle confinement}\label{sec:cage}
Keep $N,d$ fixed. On the labelled configuration torus of dimension $n=Nd$,
assume the drift $b$ is smooth and permutation-equivariant.
The diffusion matrix $A$ is smooth, symmetric and uniformly positive
definite and transforms under particle permutations as a tensor. Set
\[
 L=A:\nabla^2+b\cdot\nabla,\quad S_*=\dv(A\nabla),\quad
 w=b-\dv A,\quad v=w-A\nabla\log p,\quad e=v^\top A^{-1}v .
\]
Here $(\dv A)_i=\sum_j\partial_j A_{ij}$, $p>0$ is the smooth symmetric
stationary density, and $\dv(pv)=0$. The uniform density for $S_*$ is
$p_*=\ell^{-n}$. Compared generators always use exactly the same $A$,
including cross-particle blocks. Here $A$ means half the local noise
covariance per unit time. Knowledge of a mechanical mobility without its
noise normalization is not such a calibration.

At a configuration $z$ with distinct particle centers choose disjoint closed
physical cubes $Q_i$ of half-width $\epsilon$ about $z_i$. Look for images
$M_T$ with zero mass off their union and exactly one unit in each.
An excursion to the open exterior would contribute positive residence time
by continuity. A continuous path in the union cannot change cubes, so the
mass in a cube counts its particles. Face hits strictly before $T$ followed
by one-sided confinement have probability zero: the normal coordinate has
bounded drift and locally nondegenerate quadratic variation, and crosses
both ways immediately after a hit. Initial and terminal faces have zero
stationary probability. Thus up to null sets the event is survival to $T$
in one of $N!$ disjoint labelled product cells, with its stationary start.
Write $P_b(\epsilon,z,T)$, $P_*(\epsilon,z,T)$ for the probabilities in the
two stationary systems. Permutation invariance gives equal contributions
from the sectors in each system. This uses equivariance of the dynamics,
not just symmetry of the one-time density.

\begin{theorem}[Matched-cell ratio]\label{th:cell}
For every such $z$ and fixed $T>0$,
\begin{align}
 h_T(z)&:=p_*\lim_{\epsilon\downarrow0}
   \frac{P_b(\epsilon,z,T)}{P_*(\epsilon,z,T)}
   =p(z)e^{-TV(z)},\label{eq:cell}\\
 V&=\tfrac12\dv w+\tfrac14w^\top A^{-1}w
   =\frac{\dv(A\nabla\sqrt p)}{\sqrt p}+\tfrac14 e . \label{eq:V}
\end{align}
Consequently, if $A$ is known, the laws of full images at two distinct known
positive durations $T_1,T_2$ determine $p$, $e$ and $\sigma=\int pe$.
If $p$ and $A$ are known, one duration suffices. In that case the reversible
generator $S_p=p^{-1}\dv(pA\nabla)$ satisfies
\begin{equation}\label{eq:rev}
 e(z)=-\frac4T\lim_{\epsilon\downarrow0}\log
     \frac{P_b(\epsilon,z,T)}{P_{\rm rev}(\epsilon,z,T)} .
\end{equation}
\end{theorem}

\begin{proof}
We prove the principal decay and the stationary overlap separately.
For one labelled product cell $C_\epsilon$, the probability is
$\int_{C_\epsilon}p(x)(e^{TL_D}1)(x)\dd x$, with $L_D$ the killed
generator. All operators in the following calculation have Dirichlet
boundary conditions. Choose the affine $g$ vanishing at the center with
gradient $\frac12 A(z)^{-1}w(z)$, and put $B=w-2A\nabla g$.
Then $B=O(\epsilon)$ and $\dv B=O(1)$ there. Direct conjugation gives
\begin{equation}\label{eq:gauge}
 e^g L e^{-g}
   =S_*+\underbrace{B\cdot\nabla+\tfrac12\dv B}_{K}
     -V+\tfrac14B^\top A^{-1}B .
\end{equation}
Indeed conjugating $S_*$ adds $-2A\nabla g\cdot\nabla-
\dv(A\nabla g)+\nabla g^\top A\nabla g$, and conjugating $w\cdot\nabla$
adds $-w\cdot\nabla g$. This gives \eqref{eq:gauge}. The real part of
$\pair u{Ku}$ vanishes for zero boundary trace by integration by parts.

Under $x=z+\epsilon\xi$ scale the positive reference decay operator
$-S_*$ by $\epsilon^2$ to obtain $H_\epsilon$ on the fixed unit cube
$(-1,1)^n$. Its form is $\int\nabla\overline u^\top A(z+\epsilon\xi)
\nabla u\,\mathrm d\xi$. The form differs relatively by $O(\epsilon)$
from that with constant $A(z)$. Min--max convergence and simplicity of
the positive Dirichlet ground state of the frozen operator give uniform
bounds on its lowest eigenvalue $\mu_\epsilon$ and a gap $\gamma>0$
above it. The normalized positive eigenfunctions $\phi_\epsilon$ converge
in $L^2$ to the frozen one: the form bound gives compactness, and every
limit has minimal frozen energy. Thus $\int\phi_\epsilon$ stays bounded
away from zero.

The scaled gauged decay operator has the form $H_\epsilon+D_\epsilon$.
The derivative coefficient of $D_\epsilon$ is $-\epsilon B$, hence
$O(\epsilon^2)$ on the fixed cube, and its multiplication terms are also
$O(\epsilon^2)$. In particular
$\norm{D_\epsilon}_{H^1_0\to L^2}=O(\epsilon^2)$. On the circle
$|\zeta-\mu_\epsilon|=\gamma/3$, the reference resolvent maps $L^2$ to
$H^1_0$ uniformly. This follows from its spectral $L^2$ bound and the
form estimate applied to $(H_\epsilon-\zeta)u=f$. The resolvent
Neumann series therefore shows the perturbed Riesz projection
$\widetilde P_\epsilon$ differs from
$P_\epsilon=\phi_\epsilon\otimes\phi_\epsilon$ by $O(\epsilon^2)$ as
a map $L^2\to H^1_0$. The projection has rank one and its eigenvalue
$\widetilde\mu_\epsilon$ is real by conjugation symmetry.
Normalize $\psi_\epsilon=\widetilde P_\epsilon\phi_\epsilon/
\pair{\phi_\epsilon}{\widetilde P_\epsilon\phi_\epsilon}$. It differs
from $\phi_\epsilon$ by $O(\epsilon^2)$ in $H^1_0$. Pairing its eigenvalue
equation against $\phi_\epsilon$ gives
\[
 \widetilde\mu_\epsilon-\mu_\epsilon
   =\pair{\phi_\epsilon}{D_\epsilon\phi_\epsilon}+O(\epsilon^4)
   =\epsilon^2 V(z)+O(\epsilon^3).
\]
The skew term has zero expectation against the real eigenfunction.
The $B$-square costs $O(\epsilon^4)$ and smooth $V$ varies by $O(\epsilon)$.
The corresponding unscaled rate difference is $V(z)+O(\epsilon)$.

It remains to justify keeping only the first mode at this fixed physical
time in a nonselfadjoint heat content. If $\widetilde P_\epsilon u=0$,
then $\norm{P_\epsilon u}_2\le O(\epsilon^2)\norm u_2$. The reference
form of $u$ is at least $(\mu_\epsilon+\gamma-O(\epsilon^4))\norm u_2^2$.
The perturbation changes the real part by at most
$O(\epsilon^2)\norm u_2^2$ because the first-order term with its half
divergence is skew. On this invariant complement, differentiation of the
semigroup norm squared and integration of the resulting inequality give
decay at rate at least $\mu_\epsilon+\gamma/2$ for small $\epsilon$.
This applies first to domain vectors and then by density. At rescaled
time $T/\epsilon^2$ the complementary contribution is exponentially
small relative to the principal term in both kernels.

For the overlap, abbreviate $p(z+\epsilon\xi)$ and $g(z+\epsilon\xi)$
by $p_\epsilon$ and $g_\epsilon$. The principal terms in the two
probabilities, after canceling $N!\epsilon^n$, are respectively
\[
 e^{-T\widetilde\mu_\epsilon/\epsilon^2}
 \pair{p_\epsilon e^{-g_\epsilon}}{\widetilde P_\epsilon e^{g_\epsilon}},
 \qquad
 e^{-T\mu_\epsilon/\epsilon^2}\,p_*\pair{1}{P_\epsilon 1}.
\]
Both endpoints matter because the start is sampled from stationarity
rather than fixed at the center. The denominator overlap
$|\int\phi_\epsilon|^2$ before the factor $p_*$ stays bounded below.
Since $p_\epsilon=p(z)+O(\epsilon)$ and $e^{\pm g_\epsilon}=1+O(\epsilon)$,
the ratio of overlaps tends to $p(z)/p_*$. Combining this with the
unscaled rate difference gives \eqref{eq:cell}.

Set $f=\sqrt p$, substitute $w=2A\nabla f/f+v$ and expand.
The mixed contribution $v\cdot\nabla f/f$ cancels $\dv v/2$
because $\dv(pv)=0$. The pure gradient terms sum to $\dv(A\nabla f)/f$.
This proves \eqref{eq:V} and, by comparison with $v=0$ at the same $p,A$,
\eqref{eq:rev}. In the absence of static data the two image laws give
\[
 \log p=\frac{T_2\log h_{T_1}-T_1\log h_{T_2}}{T_2-T_1},\qquad
 V=\frac{\log h_{T_1}-\log h_{T_2}}{T_2-T_1}.
\]
All fields extend from pairwise distinct centers to the diagonals by the
assumed smoothness, and the diagonals have zero volume. To obtain $e$ one can use the recovered smooth $p$ in \eqref{eq:V},
or compute the matched $S_p$ probabilities and apply \eqref{eq:rev}.
The former route takes two spatial derivatives of $\sqrt p$ and one of
$A$. It differentiates the exact recovered fields, not the finite-cell
asymptotics. No derivative convergence of a finite-cell reconstruction
is asserted.
\end{proof}

\begin{corollary}[Calibration in known diagonal axes]\label{cor:diag}
Suppose that $A$ is diagonal in the known laboratory configuration coordinates,
but that its positive diagonal entries are unknown smooth functions of the
whole configuration. At any one known duration the full image law determines
them. The two-duration conclusion of Theorem~\ref{th:cell} then needs no
external mobility input.
\end{corollary}
\begin{proof}
Replace the labelled product cube by the product of physical boxes with
coordinate half-widths $\epsilon s_j$, $s_j>0$, $1\le j\le n$. At distinct
centers these can be chosen independently. Rescaling onto the corresponding
fixed rectangle as above shows that $-\epsilon^2\log P_b/T$ tends to the
frozen Dirichlet first eigenvalue. Indeed the first rate tends to its frozen
value in scaled units, and the prefactor is a positive constant times
$\epsilon^n(1+o(1))$. Separation of the frozen rectangle operator gives
$(\pi^2/4)\sum_j A_{jj}(z)s_j^{-2}$. Vary one $s_j$ at a time to determine
each entry. In particular, if $\Lambda(s)$ denotes that limit, changing
only $s_j$ from $1$ to $t\ne1$ gives
$A_{jj}(z)=4[\Lambda(s)-\Lambda(\mathbf1)]/[\pi^2(t^{-2}-1)]$.
The coordinate $j$ is attached to its occupied spatial box, not to a
tracked label. Smooth continuation again handles the diagonals.
\end{proof}

Confinement asymptotics and their relation to Onsager--Machlup actions
are classical. Tube comparisons of a path with its time reversal give
pathwise medium entropy \cite{ka}; a static tube is its own reversal. In
\eqref{eq:rev} the tube has the \emph{same geometry} for two generators
with different currents. Geometry matters for variable diffusion
\cite{kca}. We do not infer an uncalibrated general matrix from rectangular
events, nor a current direction from its squared norm. In dimension greater
than one the stationary current is not a single integration constant.
One value of $h_T$ alone does not separate $p$ and $e$ by the above
algebra, which does not prove nonidentifiability from the entire image law.
A single harmonic has not been shown to resolve occupancy sectors for
interacting particles: in a multiwell tilt several particles can occupy
the same well.

The shrinking-cell limit has a substantial sampling cost even when the
reference is exact (Figure~\ref{fig:cells}).

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/cells.pdf}
\caption{Two-ring confinement controls on $49\times49$ interiors.
(A,B) Signed relative errors $100(\widehat q/q-1)$ for $q=p/p_*$
and $q=e$, respectively, at the indicated separations $r$. Density uses
two shutters ($T=0.47,0.81$); the rate at $T=0.81$ uses the matched reversible
comparison with the \emph{true} density, not a derivative of the density
fit. (C) The base-ten log probability in the driven model at $T=0.81$
falls below $-130$ at both centers. Markers denote the four finite cell
widths tested in Section~\ref{sec:tests}; these probabilities are not
empirical frequencies.}
\label{fig:cells}
\end{figure}

\section{A lower certificate at finite resolution}\label{sec:finite}
Let $p,A$ be known as in Section~\ref{sec:cage}. Let $K(\omega,\cdot)$ be the observation kernel, identical in both
systems, with $K(\omega,\cdot)=K(\omega^{\leftarrow},\cdot)$ for a path
and its time reverse. This allows, for instance,
identical camera noise applied to a time-even blurred image. For a fixed
finite partition of the observation, let $r_j$ and $q_j$ denote bin
probabilities for the actual and matched reversible systems, respectively.

\begin{proposition}\label{prop:bit}
With $[t]_+=\max(t,0)$,
\begin{equation}\label{eq:bin}
 \sigma\ \ge\ \frac4T\sum_{j:q_j>0}q_j[\log(q_j/r_j)]_+ .
\end{equation}
\end{proposition}
\begin{proof}
Under the stationary reversible law with generator $S_p$, let $W$ be
the driving Brownian motion and $\theta=(2A)^{-1/2}v$. The drift changes
$\pm v$ have likelihoods $\exp(\pm M-B)$, with
$M=\int_0^T\theta(X_s)\cdot\mathrm dW_s$ and
$B=\frac12\int_0^T|\theta(X_s)|^2\dd s=\frac14\int_0^T e(X_s)\dd s$.
Bounded coefficients ensure equivalence of the path laws. Since
$\dv(pv)=0$, these two stationary generators are adjoints of each other
in $L^2(p)$ and their paths are reversals in law. Attach the same conditional draw from $K$ to each path law. The likelihoods
on this joint space are unchanged, and the two driven laws give bin $j$
the same probability $r_j$. Equivalence implies $r_j>0$ whenever
$q_j>0$. Averaging conditionally on that bin gives
\[
 \frac{r_j}{q_j}=\E_{\rm rev}[e^{-B}\cosh M\mid j]
 \ \ge\ \E_{\rm rev}[e^{-B}\mid j]
 \ \ge\ e^{-\E_{\rm rev}[B\mid j]}.
\]
The conditional mean of $B$ is nonnegative. Taking positive parts and
summing gives \eqref{eq:bin} because $\E_{\rm rev}B=T\sigma/4$.
\end{proof}
The sum dominates the reverse relative entropy, which includes negative
summands. It can respond to first order in a change of bin probabilities,
whereas relative entropy responds quadratically near a strictly positive
reference law. For a prescribed binning one may replace each $q_j$ by a
simultaneous lower confidence endpoint and $r_j$ by an upper one, retaining
only the positive terms. The clipped summand is increasing in $q_j$ and
decreasing in $r_j$ where it is nonzero. Bins chosen on the testing data
need their own selection correction. A wrong reference cannot be repaired
by increasing the number of exposures. The action decomposition used here
belongs to the theory of fluctuations of driven diffusions \cite{maes}.
Coarse-graining effects on empirical densities and currents are analyzed
by Dieball and Godec \cite{dg}.

\section{Forward checks and the cost of an exposure law}\label{sec:tests}
\subsection{One ring: calibration and reversal}
Take $T=0.6$, $J=0.068$ and
\[
 a(x)=0.8+0.18\cos(x-0.3)+0.05\sin(2x),\qquad
 p(x)\propto\exp\{0.52\cos(x+0.25)+0.14\sin(2x-0.1)\}.
\]
For a periodic mesh of spacing $\Delta$, specify forward and backward
jump rates across each consecutive face by
\[
 p_i r_{i,i+1}=\frac{a_{i+1/2}p_{i+1/2}}{\Delta^2}
                   +\frac{J}{2\Delta},\qquad
 p_{i+1} r_{i+1,i}=\frac{a_{i+1/2}p_{i+1/2}}{\Delta^2}
                   -\frac{J}{2\Delta}.
\]
Thus stationarity and constant net flux on the lattice are enforced
before any inversion. At 48 equally spaced angles the tilted backward
generator gives $F_b$ using both left and right eigenvectors. Four low
modes were retained; comparison with eight at angle $0.32$ changed
$\log F_b$ by less than $3\times10^{-14}$ at the four tested tilts on 1024 sites.
This compares two truncations, not either to an exact continuum value.
The large-tilt slope between $32768$ and $131072$ estimates $a$
after removing the $-\frac14\log\lambda$ overlap and correcting the
leading finite-difference ground-energy shift $-\lambda\Delta^2/32$.
The latter follows from the central-difference quartic derivative on the
local Gaussian. A periodic cubic interpolation of the estimated values
defines the reference. At lower tilts, a periodic conservative
finite-difference solve for $\log f,C$ uses \eqref{eq:inv} and normalization.

On 2048 sites the maximum absolute calibration error at the 48 angles was
$7.94\times10^{-5}$. The true rate is $0.285078$. In
Table~\ref{tab:ring} the last column holds the coarser-grid reconstruction
using the same 48 target angles.

\begin{table}[htbp]
\centering
\caption{One-ring inversion at 48 angles from the same harmonic. Columns 2--4 use 2048 sites. Density errors are per radian on $[0,2\pi)$; currents and rates are per unit model time.}\label{tab:ring}
\begin{tabular}{rrrrr}\toprule
Tilt $\lambda$ & $\max|\widehat p-p|$ & $\widehat{|J|}$ &
 $\widehat\sigma$ & $\widehat\sigma$ (1024 sites)\\ \midrule
256 & 0.006669 & 0.067864 & 0.278998 & 0.278909\\
1024 & 0.003398 & 0.068167 & 0.283880 & 0.283689\\
4096 & 0.001727 & 0.068077 & 0.284370 & 0.283977\\ \bottomrule
\end{tabular}
\end{table}

Reversing the flux changed the
tested forward $\log F_b$ values at angle zero by less than $2\times10^{-12}$.
A separate control used $J=0$, $a=0.8$, and
$\ell p=1+s\cos(2x)$ for $s=0,0.35$. Both first-harmonic means vanish.
The log transforms at $(y,\lambda)=(0,256)$ were $-7.8761$ and $-7.3780$.
Thus even equilibrium distributions with indistinguishable first means
can give different tails of this same mode.

Write $\overline Q_\lambda$ for the direct average over $M$ independent images. Then
\[
 \frac{\operatorname{Var}(\overline Q_\lambda)}{(\E\overline Q_\lambda)^2}
 =\frac{1}{M}\left(\frac{F_b(y,2\lambda)}{F_b(y,\lambda)^2}-1\right).
\]
The logarithm of the factor in parentheses is
$(2-\sqrt2)T\sqrt{a(y)/2}\sqrt\lambda+o(\sqrt\lambda)$.
On the 1024-site forward model at $y=0.32$ the base-ten logs of the
second-moment ratios were $2.13$, $7.62$, $20.53$ and $40.32$ at
$\lambda=256,4096,32768,131072$. Subtract one from the ratios themselves
for the exposure counts giving unit relative variance, before rounding up to an integer. Thus the highest
calibration tilt would cost about $10^{40}$ images for direct empirical
averaging. This cost is estimator-specific. An error in $a(y)$ also leaves
an uncancelled term of order $\sqrt\lambda$ in the log comparison.
The ideal inverse takes its calibration limit first and is not a uniform
error bound for successive fits.

\subsection{Collective power for two interacting rings}
Use the difference-coordinate example of Section~\ref{sec:high}, with
$D=0.7$, $\kappa=1.6$, and $T=0.8$. In the basis
$E_m=\exp(\ii kx_2+\ii mr)$ the diffusion part has diagonal
$-D[m^2+(k-m)^2]$. The drift acts by multiplication of $E_m$ by
$\ii k(c_0+c_1\cos r)+\ii D\kappa(k-2m)\sin r$.
Thus the generator is tridiagonal and the collective input is $E_0+E_k$.
The left contraction uses the exact weights
$\av{e^{\ii jr}}=I_{|j|}(\kappa)/I_0(\kappa)$, with $I_j$ the modified
Bessel functions. Two solves with $-L$ and the positive-time exponential
in \eqref{eq:R} give the forward power. The high-$k$ heat remainder was retained for low modes and omitted only when $Dk^2T/2\ge45$.
Indeed the common translation derivative is $\ii k$ throughout the fiber,
so the real Dirichlet form is at least $Dk^2/2$ times the norm squared. Truncating $m$ from $-20$ to $k+20$ and replacing 20 by 28
gave indistinguishable estimates to the precision below.

The shear uses $(c_0,c_1)=(-0.4,1.5)$, its reverse flips both signs, and
the zero one-body flux row uses $c_1=1.5$. The canceled-traffic row takes
the positive constant velocity specified in Section~\ref{sec:high}.
The agreement in Table~\ref{tab:high} concerns a model solve rather
than imaging data.

\begin{table}[htbp]
\centering
\caption{Finite-wave-number estimates in \eqref{eq:sig}. The null can be
negative, and a driven estimate can exceed the truth.}\label{tab:high}
\begin{tabular}{lrrrrr}\toprule
Current choice & $k=3$ & $8$ & $32$ & $96$ & True $\sigma$\\ \midrule
Equilibrium & $-0.53611$ & 0.07168 & 0.00381 & 0.00042 & 0\\
Shear or reverse & 1.30244 & 2.32652 & 2.27410 & 2.27017 & 2.26968\\
Zero one-body flux & 0.15799 & 1.32419 & 1.45456 & 1.46609 & 1.46757\\
Canceled traffic & 0.38567 & 1.44660 & 1.39184 & 1.38893 & 1.38857\\ \bottomrule
\end{tabular}
\end{table}

\subsection{Two cells and one noisy bit}
For a distinct test of the confinement theorem take two rings with
$a(r)=0.7(1+0.25\cos r)$, $A=a(r)\,\mathrm{Id}$,
$p/p_*=\exp(1.1\cos r)/I_0(1.1)$, and both velocities
$v_i=-0.35+1.6\cos r$. Killed finite-difference generators on product cells
use reversible face conductances and opposing half-flux corrections
proportional to $pv_i$ at each face. The two coordinates cancel the
discrete flux divergence since their shifts of $r$ have opposite signs.
Outward jumps at each boundary kill rather than wrap. At physical times
$0.47$ and $0.81$ six low modes with left and right eigenvectors give
the survival estimates including both labelled sectors. The density estimate
in Table~\ref{tab:cage} uses the two-time intercept, with no static density
in that inference. The rate estimate at $T=0.81$ uses \eqref{eq:rev} with the \emph{true}
$p$ in its comparator. Agreement of the two tests is not evidence for the
accuracy of differentiating a fitted $p$.

\begin{table}[htbp]
\centering
\caption{Two interacting rings. Cell half-width decreases at fixed
$49\times49$ interior mesh size. Both $\widehat e$ and the base-ten log event probability use the longer shutter, $T=0.81$.}\label{tab:cage}
\begin{tabular}{rrrrr}\toprule
$r$ & $\epsilon$ & $\widehat{p/p_*}$ & $\widehat e$ & $\log_{10}P_b$\\ \midrule
$-2.50$ & 0.650 & 0.45919 & 7.42708 & $-4.98$\\
        & 0.085 & 0.31455 & 9.46582 & $-139.12$\\
        & limit (true) & 0.31238 & 9.51364 & \\
$-1.65$ & 0.650 & 0.73091 & 1.06405 & $-4.51$\\
        & 0.085 & 0.69149 & 0.67209 & $-168.25$\\
        & limit (true) & 0.69120 & 0.66207 & \\ \bottomrule
\end{tabular}
\end{table}

On $29\times29$ interiors the smallest-cell rate estimates were $9.43262$
and $0.66968$, respectively. Decreasing the physical cell width does not
replace refinement of the scaled grid. Reversal changed the two-time log
probabilities by less than $2\times10^{-12}$ across these checks. No test
of off-diagonal mobility is implicit in this scalar-mobility example.

Finally take $a=1$, $p=1/\ell$, constant $b$ and $T=2$. Given one exposure,
record a single bit with conditional success probability $|Z|^2$. The mean
$q$ in the reversible reference is $0.567668$. The mean $r$ at drive $b$
is $(2/T)\Rea[z^{-1}-(1-e^{-Tz})/(Tz^2)]$ for $z=1-\ii b$.
At $b=0.4$ this is $0.550511$. The clipped bound from the success and
failure bins is $0.034842$, versus $0.001193$ for $(4/T)$ times reverse
relative entropy, and true $\sigma=0.16$. At $b=0.1$ the three figures
are $0.002180$, $0.00000483$, and $0.01$. At zero drive both lower
certificates vanish. Changing the sign of the drive conjugates the complex
expression, leaving every bit probability unchanged.

\paragraph{What the instruments would have to resolve.}
For the collective-power method the wave number must resolve the drift's
spatial variation while remaining within the optical passband and the
overdamped dynamical regime. In particular $(Dk^2)^{-1}$ must remain a
diffusive time and $Dk^2T\gg1$. A nonzero transfer function attenuates
power by its squared modulus, and a hard cutoff destroys the corresponding
modes. The confinement method instead needs exact outside mass and unit
occupancies, which shot noise, unequal brightness, pixels and point-spread
tails can obscure. Nearby durations amplify errors through
$|T_2-T_1|^{-1}$. Neither method addresses hidden coordinates, hard contacts,
jumps, degenerate noise, or uniform limits in particle number. The ring
inverse trades access to higher spatial frequencies for distributional
precision near the edge of the fundamental harmonic. None of the forward
calculations establishes that a laboratory camera has that precision.

\clearpage
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 Ultra and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}